\documentclass[11pt,reqno]{amsart}
\PassOptionsToPackage{update=false}{epstopdf}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=1.18in,includehead]{geometry}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usepackage{url}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Band movements and sharp bounds for pallet loading},
 pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\N}{\mathbb Z_{\ge0}}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ce}[1]{\left\lceil #1\right\rceil}
\newcommand{\res}[2]{\langle #1\rangle_{#2}}
\newcommand{\opt}{\operatorname{Opt}}
\newcommand{\ind}[1]{[\,#1\,]}
\allowdisplaybreaks[2]
\title[Band movements in pallet loading]{Band movements and sharp bounds for pallet loading}
\author{Nazeeh Abdul-Hadi}
\subjclass[2020]{Primary 05B45, 68Q25. Secondary 52C15, 05C38}
\keywords{Pallet loading, orthogonal packing, succinct certificates, reachability}
\date{}
\begin{document}
\begin{abstract}
We give polynomial bit-time decisions for classes of rectangular
pallets packed with identical rectangles admitting quarter turns.
A projection at a candidate optimum forces two totals for the
motion of groups of vertical bands. We characterize which pairs of
totals are feasible, and prove that requiring each group to be
consecutive preserves feasibility. This yields sharp exclusions at
every width and matching constructions on long pallets. In one
family the shorter tile side is \(42t+5\) and a certificate indexes
a sequence of \(7t+3\) movements. Increasing the width by one
short tile side makes the rounded bound miss by one tile.
A second criterion counts the returns possible in a pass across
the horizontal rows. It gives exact optima for two residue classes
under explicit size conditions. The unrestricted binary certificate
question remains open.
\end{abstract}
\maketitle

\section{The problem and a sharp example}

Problem~55 of the Open Problems Project asks for the complexity of
the following decision \cite{TOPP}. Given positive integers
\(A,B,u,v,n\) in binary, do \(n\) rectangles of sides \(u,v\) fit
inside an \(A\) by \(B\) rectangle? Each tile can have either
axis-parallel orientation, translations are real, and only the
interiors must be disjoint. A list of the tiles can be exponential
in the input length \(\mathcal L\). Membership in \(\mathsf{NP}\)
is open \cite{Marenco}.

Our first example uses just one of the two lengths as a constant.
It illustrates why the positions of intervals matter even after
the sums of column counts have been determined. Write
\(\opt(W,H;a,b)\) for the maximum count and \(\res{x}d\) for
the least nonnegative residue modulo \(d\).

\begin{theorem}\label{ex}
For \(d\ge1,\ j\ge0\) integers, put
\[
 b=7d+3,\qquad W=(13+7j)b-4,\qquad H=8b-1 .
\]
Then
\[
             \opt(W,H;7,b)=104d+37+jH .
\]
At most ten rectangular grids suffice.
\end{theorem}

For instance \(196\) by \(79\) admits \(220\) tiles of size
\(7\) by \(10\). The sample bounds of \cite{Turns} allow \(221\).
We derive an extra obstruction from stretches of columns between
zeros in the vertical count.

\subsection{Normalization}

Divide all lengths by the greatest common divisor of \(u,v\).
Floor the scaled pallet dimensions and call the resulting coprime
tile lengths \(a\le b\). Flooring both lower coordinates of every
scaled tile preserves each true separation and wall inequality,
since the tile lengths are integral. Conversely scale back any
such integral packing. Use half-open intervals and number the unit
rows and columns from zero.

One may also shorten each pallet side to the greatest nonnegative
integer combination of \(a,b\) at most that side. Indeed choose
one true separation per pair. On each axis draw edges from earlier
to later tiles for the chosen separations, giving each edge the
length of the earlier tile on that axis. These graphs are acyclic.
Move each lower endpoint to the maximum length of a path ending
at the tile, with the empty path allowed. The inequalities still
hold, the lower coordinates have only decreased, and all upper
coordinates are now combinations of the stated kind. The two
maximizations of wall length take polynomial bit time by
fixed-dimensional integer programming \cite{Lenstra}. Call the
resulting pallet \(W\) by \(H\), interchanging axes as convenient.
All subsequent constructions use these units. In the examples
we can work directly with the displayed walls.

A grid is a gapless rectangular array of tiles of one orientation.
Its lower corner, orientation and two multiplicities determine the
tile locations. In a grid list we test only the bounding rectangles
and the sum of the multiplicity products. At any stage a larger
packing certifies a smaller request by taking a subset.

\subsection{Zero columns}

Call a tile of width \(a\) vertical and a tile of width \(b\)
horizontal, assuming \(a<b\). Let \(V(x),B(x)\) be the respective
counts on column \(x\). The horizontal projection of each vertical
tile is an interval of length \(a\). We record its start modulo
\(a\), called its phase.

\begin{lemma}\label{zero}
Suppose the multiplicity of a finite family of integral intervals
of length \(a\) on \([0,W)\) is either zero or congruent to a
fixed nonzero residue modulo \(r\). Then each maximal stretch
of positive multiplicity has length divisible by \(a\).
\end{lemma}
\begin{proof}
At the first column \(x\) of a stretch all active intervals
have phase \(\res{x}a\). On passing the boundary \(y\) only
the count in phase \(\res{y}a\) can change. At an internal
boundary the change is zero modulo \(r\). Thus the count in
the initial phase remains nonzero modulo \(r\) until the
stretch ends. Its right endpoint has to be congruent to \(x\)
modulo \(a\). This applies at the walls by extending the
multiplicities by zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ex}]
Put \(Q=13+7j\). One more tile would leave \(b+4\)
unit cells vacant. Suppose there is such a packing, discarding
any surplus. A sample of columns consists of all \(x\) with a
given residue modulo \(b\). There are \(b-4\) long samples
of size \(Q\) and four short ones of size \(Q-1\). Let
\(l,t\) be the minimum numbers of vacant cells on a long and
a short sample, respectively. Each sample meets every horizontal
tile once. Thus if \(X\) is their count and \(U,V\) are the
sums of the vertical counts on the two minimizing samples,
\[
 l=QH-7X-bU,\qquad t=(Q-1)H-7X-bV .
\]
Now \((b-4)l+4t\le b+4\), so \(l\le2,\ t<b\) since
\(b\ge10\). Subtracting gives \(t=l+1,\ U=V+8\).

Write \(w=H-7B(x)-bV(x)\) for the waste in one column.
For \(v=V(x)\in[0,7]\) one has
\(w\equiv 3(3-v)\pmod 7\), giving
\[
                 v\le 3+2w,\qquad 2v+3w\ge6.
\]
The two minima therefore give \(U\le3Q+2l\) and
\(2V+3t\ge6(Q-1)\). These force \(l\ge1\).
It follows that \(l=1,\ t=2\), and the sum of these
sample minima is already the whole waste. Every sample of
the same size has the same waste and hence the same vertical sum.
Both column inequalities must be tight on their respective
samples, since \(U=3Q+2,\ V=3Q-6\).

The long samples consist of columns with odd vertical count.
On the short samples the count is zero or three, with just one
zero on each sample. Lemma~\ref{zero} with \(r=2\) gives
\(7\mid W-4\), contrary to \(7\mid W\).

For the packing first take \(j=0\). Let \(K=3d+1,\ R=2d+1\).
The table specifies the lower corner of each grid, its tile
width and height, then the number of columns and rows.
\[
\begin{array}{rr|rr|rr}
x&y&w&h&\text{columns}&\text{rows}\\ \hline
0&0&b&7&11&R\\
0&7R&b&7&6&K\\
0&7(K+R)&7&b&6d+2&3\\
6b-4&7R+3b&b&7&7&K\\
6b&7R&7&b&6d+2&2\\
6b&7R+2b&7&b&b-1&1\\
12b-4&2b&b&7&1&R\\
11b&0&7&b&2d&2
\end{array}
\]
At the first change in order, on \([6b-4,6b)\), the two
horizontal groups of height \(7K=3b-2\) fit at opposite
ends of a space of height \(7K+3b\).
On \([11b,12b-4)\) two vertical groups of height \(2b\)
fit at opposite ends of height \(2b+7R=4b+1\).
Elsewhere the grids are in disjoint layers as shown in
Figure~\ref{picture}. The count is \(104d+37\).
Append width \(7jb\), using \(K+R\) horizontal rows below
three vertical bands, to add \(jH\) tiles.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.083cm,y=.075cm]
\newcommand{\boxrow}[7]{%
  \fill[black!#7] (#1,#2) rectangle ++(#3*#5,#4*#6);
  \foreach \i in {0,...,#5} \draw[thin] (#1+\i*#3,#2) -- ++(0,#4*#6);
  \foreach \j in {0,...,#6} \draw[thin] (#1,#2+\j*#4) -- ++(#3*#5,0);}
\boxrow{0}{0}{10}{7}{11}{3}{10}
\boxrow{0}{21}{10}{7}{6}{4}{10}
\boxrow{0}{49}{7}{10}{8}{3}{30}
\boxrow{56}{51}{10}{7}{7}{4}{10}
\boxrow{60}{21}{7}{10}{8}{2}{30}
\boxrow{60}{41}{7}{10}{9}{1}{30}
\boxrow{116}{20}{10}{7}{1}{3}{10}
\boxrow{110}{0}{7}{10}{2}{2}{30}
\draw[thick] (0,0) rectangle (126,79);
\draw[<->] (0,-4) -- node[fill=white,font=\small] {\(126\)} (126,-4);
\draw[<->] (-4,0) -- node[fill=white,font=\small,rotate=90] {\(79\)} (-4,79);
\end{tikzpicture}
\caption{The eight grids for \(d=1\). The vertical tiles are
darker. The waste is \(8+6+40+30=84\) cells.}
\label{picture}
\end{figure}

\subsection{The general tests}

Our main tool is Theorem~\ref{move}. It gives an exact arithmetic
test for a prescribed number of movements of each of two sizes.
Lemma~\ref{interval} obtains such movements from interval
multiplicities, with no assumption on the layout of the packing.
Theorem~\ref{exchange} constructs a layout from feasible movements.
We apply the two implications to resolve the last count in a
class of the strip bounds of \cite{Turns}. The family in
Corollary~\ref{paired} allows both wall lengths, both tile sides
and the requested count to grow exponentially in \(\mathcal L\).
Theorem~\ref{pass} gives a different test when there is no excess
waste over a product of remainders.

Earlier work on the same question gives a period in the width
\cite{Period}, constructions using ordered bands \cite{Uniform},
and effective algorithms with parameter dependence on the
numerical value of the short tile side \cite{Equality,Turns}.
A test in \cite{Intervals} uses the terminal phases after a single
filled gap. Our two-size test keeps the exact totals of both signs,
including when the group sizes are large. We state all size
requirements for the new constructions. In particular the
necessity of a movement is used only when the column profile
forces the corresponding two totals.

\section{Two sizes of moving groups}\label{groups}

Place \(\beta\) tokens on the residues modulo a positive integer
\(a\), all initially at zero. Fix \(1\le k,r\le\beta\). A forward
step advances \(k\) tokens now at a common residue by one. A
backward step decreases the residue of \(r\) tokens now at a
common residue by one. Prescribe exactly \(N\) forward steps
and \(P\) backward steps, with \(N,P\ge0\). The target has every
token at \(\rho\), where \(0\le\rho<a\). In the ordered problem
the tokens have fixed indices \(0,\ldots,\beta-1\), and each step
uses consecutive indices. A \emph{turn} repeats one step on the
same group a positive number of times.

Put
\[
 d=\gcd(k,r),\quad K=k/d,\quad R=r/d,\quad
 n=\fl{\beta/d},\quad M=K+R .
\]
For integers \(x\) define
\[
                    A(x)=\max(\rho x,(\rho-a)x).
\]
Here \(n\) is local to the movement problem. For \(\rho>0\)
require \(d\mid\beta\). A path of increasing residue by \(K\)
on the \(M\)-cycle takes ordinary steps \(+K\) or \(-R\)
on the representatives \(0,\ldots,M-1\). Count these two
types by \(u,v\), respectively, with a negative sign for
traversals in reverse.

\begin{theorem}\label{move}
Unordered reachability and ordered reachability are equivalent.
In addition to the divisibility requirement above, the criterion
is the existence of nonnegative integers \(s,t,T\), \(T<a\),
and integers \(u,v\) such that
\begin{equation}\label{costs}
              N=A(u)+RT+as,\qquad P=A(v)+KT+at,
\end{equation}
with the following rules.
\begin{enumerate}
\item If \(\rho=0\) take \(u=v=0\).
\item If \(n<M-1\) take \(T=0\). For \(\rho>0\), \(0\)
and \(n\) must be connected on the \(M\)-cycle after deleting
the vertices greater than \(n\). Take \(u,v\) from the unique
simple path from \(0\) to \(n\).
\item If \(n\ge M-1\) and \(\rho>0\), require
\(Ku-Rv=n\).
\end{enumerate}
The decision, a description of a sequence of turns and access
to any turn take polynomial bit time. The description takes
a linear number of bits in the input length.
\end{theorem}

\begin{proof}[Necessity]
Every residue population changes by multiples of \(d\), proving
the divisibility test. Write \(L_i\) for the number of forward
steps from \(i\) to \(i+1\), and \(B_i\) for the number of
backward steps from \(i+1\) to \(i\), cyclically.

First let \(n<M-1\). For \(0\le i<a-1\) count the tokens
in \(\{i+1,\ldots,a-1\}\), divided by \(d\). This is an
integer even if \(\rho=0\) and \(d\nmid\beta\), since the set
starts empty. Its changes trace a walk on \([0,n]\) with steps
\(\pm K,\pm R\). These edges form a subgraph of a single cycle
because \(K\) is prime to \(M\). The deleted vertices leave
a forest of paths. In this case \(K\ne R\), since otherwise
\(K=R=1\) and \(n\ge1\). Thus the signed traversal counts
are fixed by the two endpoints. The walk goes from zero to
\(n\ind{i<\rho}\), and hence
\[
          (L_i-L_{a-1},B_i-B_{a-1})=(u,v)\ind{i<\rho}.
\]
This also holds at \(i=a-1\). Nonnegativity and summation
give \eqref{costs} with \(T=0\).

For \(n\ge M-1\), conservation gives a constant \(\gamma\) with
\[
            K L_i-R B_i=\gamma+n\ind{i<\rho}.
\]
Indeed the difference from the preceding expression on the
left is the net departure from \(i\) divided by \(d\).
Within each nonempty class of indices, \(i<\rho\) or \(i\ge\rho\),
the two minima of \(L_i,B_i\) occur together. The excess over
this pair is \((R,K)t_i\) with \(t_i\in\N\), by coprimality.
If both classes occur, the first pair of minima minus the second
is \((u,v)\) with \(Ku-Rv=n\). If there is just one class,
use \((0,0)\). The smaller value across the classes in each
coordinate contributes a multiple of \(a\), the differences
contribute \(A(u),A(v)\), and \(\sum_i t_i\) gives the remaining
coefficient \(T\). Reduce it modulo \(a\), increasing \(s,t\)
as needed.
\end{proof}

\begin{proof}[Construction]
For any multiple of \(a\) prescribed by \(as\) or \(at\),
make a single turn on the first \(k\) or first \(r\) tokens
when the multiple is positive. These turns leave all phases zero.
Group the first \(nd\) tokens in consecutive packets of \(d\).
Any leftover tokens may stay at zero because in that case
\(\rho=0\).

Use a prefix of packets in a common phase \(\phi\) and a suffix
in phase zero. To extend the prefix by \(K\), advance the next
\(K\) packets by \(\phi\) forward steps. To shorten it by \(R\),
return its last \(R\) packets by \(\phi\) backward steps.
If \(T>0\), use \(\phi=T\) and traverse one full rotation on
\([0,M-1]\), starting and ending at zero. This uses \(R\)
extensions and \(K\) reductions. Thus the extra cost is
\((RT,KT)\).

For \(\rho=0\) we have finished. Otherwise place the first
\(n\) packets in phase \(\rho\) by taking the prefix length
from \(0\) to \(n\). For \(n<M-1\), follow the specified path.
In the forward direction use \(\phi=\rho\) as above. In the
reverse direction extend by \(R\) using \(a-\rho\) backward
steps and reduce by \(K\) using \(a-\rho\) forward steps.

For \(n\ge M-1\) and \(u,v\ge0\), take \(+K\) whenever
it stays at most \(n\) and \(-R\) otherwise. A reduction is
legal since before it the length is at least
\(n-K+1\ge R\). The prefix length after \(i\) turns is
\begin{equation}\label{greedy}
 x_i=iK-M\max\left(0,\ce{\frac{iK-n}{M}}\right).
\end{equation}
Indeed the subtracted multiple increases by \(M\) just when
the next addition would exceed \(n\). At \(i=u+v\) this gives
\(x_i=n\) with \(v\) reductions. For \(u,v\le0\) interchange
\(K,R\) and use the reverse direction. The remaining possibility
is \(u>0>v\), when \(u\) extensions by \(K\), then \(-v\)
extensions by \(R\), suffice. In each case the final path costs
\((A(u),A(v))\). This proves sufficiency in the ordered problem.
\end{proof}

\begin{proof}[Decision and indexing]
For the shorter range and a nonzero target, put
\(j=\res{nK^{-1}}M\). The two possible lengths are \(j,M-j\).
Test that the residues of the indicated progression through
the last step stay at most \(n\). For increment \(c=K\) or \(R\)
and length \(l\), the number exceeding \(n\) is
\[
 \sum_{i=0}^{l}\left(\fl{\frac{ic+M-1-n}{M}}-\fl{\frac{ic}{M}}\right).
\]
Such floor sums take polynomial bit time. For clarity, in a sum
over \(0\le i<N'\) of \(\lfloor(ci+w)/m\rfloor\), divide out
the affine terms so that \(0\le c,w<m\).
If \(c=0\) the remainder vanishes. Otherwise write
\(cN'+w=mq+t\), \(0\le t<m\). Counting the positive levels
by their first occurrence gives
\(\sum_{i=0}^{q-1}\lfloor(mi+t)/c\rfloor\).
This is Euclidean descent. Put \(v=\lfloor jK/M\rfloor\),
\(u=j-v\) for the forward path, and use \((u-R,v-K)\)
for the reverse path.

For the larger range with \(\rho>0\), take the solution
\(Ku_0-Rv_0=n\) with \(0\le u_0<R\). All solutions are
\[
             (u_j,v_j)=(u_0+Rj,v_0+Kj).
\]
It suffices to search
\[
        -1\le j\le J=\max(0,\ce{-v_0/K}).
\]
Indeed both coordinates are nonpositive at \(-1\), since
\(v_0<K\), and nonnegative at \(J\). A step farther out
adds \((R,K)\) times \(a-\rho\) or \(\rho\) to the two
requirements. This amount can instead be absorbed by \(T\),
reducing modulo \(a\) as above.

Choose integers \(x,y\) with \(xR+yK=1\). The only possible
coefficient is
\begin{equation}\label{cycle}
 T_j=\res{x(N-u_0\rho)+y(P-v_0\rho)-j\rho}{a}.
\end{equation}
This follows from \(A(u)\equiv u\rho\pmod a\).
Check both congruences in \eqref{costs}, which are independent
of \(j\) after this substitution. For a zero target simply use
\(u_0=v_0=j=0\).
Test the endpoints \(-1,J\) for a nonzero target. On
\(0\le j<J\) we have \(u_j\ge0,\ v_j<0\).
Increasing \(j\) by one within this interval changes \(T_j\)
by \(-\rho\) or \(a-\rho\). Consequently the forward requirement
increases by zero or \(Ra\), while the backward requirement
decreases by \(Ka\) or zero. Binary search finds the last
index meeting the forward budget, if any. It remains to check
the backward budget there.

There are at most two initial turns, \(M\) rotation turns if
\(T>0\), and \(|u|+|v|\) turns on the last path. For every
turn we can recover the prefix before and after, its phase,
the indices moved, and both cumulative costs. Use
\eqref{greedy} or its reverse for the long range and ordinary
rotation residues for the shorter one. The subtracted multiple
counts reductions, so also gives the two numbers of turns of
each sign. In the mixed case split at \(u\). All parameters,
including the indices, have bit lengths linear in that of the
input. There are a constant number of fields and the arithmetic
is polynomial in their bit lengths.
\end{proof}

\begin{example}
With \(a=7,\ k=3,\ r=2,\ \rho=0,\ N=4,\ P=6\), the totals
satisfy the conservation equations with \(T=2\). Four tokens
suffice. With three, the missing vertex of the rotation forbids
this solution. The shorter-range test requires both totals
to be multiples of seven.
\end{example}

\section{From intervals to movements and back}

\subsection{A necessary condition on the line}

\begin{lemma}\label{interval}
Suppose \(V(x)\) is the multiplicity of a finite family of
length-\(a\) intervals with integer endpoints in \([0,W)\).
For positive \(\beta,k,r\) with \(k,r\le\beta\), suppose
\begin{equation}\label{forced}
 V(x)=\beta-k A_x+r J_x,\qquad
 A_x,J_x\in\N,\quad A_x J_x=0 .
\end{equation}
Then the test of Theorem~\ref{move} succeeds for
\(N=\sum_x A_x,\ P=\sum_x J_x,\ \rho=\res Wa\).
\end{lemma}
\begin{proof}
At each column take the vector of active interval counts by
phase. Across a boundary \(y\) only coordinate \(\res ya\)
can change. Between a vector of sum less than \(\beta\) and
one of sum greater than \(\beta\), in either order, insert a
vector of sum \(\beta\), adjusting just this coordinate.
The inserted vector is nonnegative since its entries are
between the original entries. Adjoin a vector of sum \(\beta\)
concentrated at zero at the left wall and one concentrated at
\(\rho\) at the right wall. Again only the boundary coordinate
changes, since all intervals present at a wall start or end there.

Between two successive vectors of sum \(\beta\) the intermediate
totals are all below or all above \(\beta\). A direct transition
between two vectors with this sum leaves the vector unchanged.
For an excursion below, express the sequence \(A_x\) as the
multiplicity of integral intervals \([l,h)\), by using a separate
interval on each maximal run above each integer level, with
zero at the two ends of the excursion. Draw an edge
\(\res la\to\res ha\) of length \(h-l\) for each interval.
The outdegree minus indegree at each phase is the initial
minus the final population there, divided by \(k\). This follows
by adding the changes of the one coordinate at each boundary.
For an excursion above, use \(J_x\), reverse the edges and
divide instead by \(r\).

Split each multigraph into directed paths from positive to
negative imbalance and directed cycles. For example, pair
incoming and outgoing edges at each vertex until only the
imbalance remains unpaired. A path can be executed with one
group of \(k\) or \(r\) tokens, since the starting populations
supply all outgoing paths. Travel the indicated lengths using
unit steps of the corresponding sign. This realizes the desired
population change. Each remaining cycle has length divisible
by \(a\), since its edges all measure travel in one direction.
Execute all these costs at the very beginning on groups at zero,
which fit by hypothesis. The sums of lengths are precisely \(N,P\).
This proves unordered reachability. Theorem~\ref{move} now
gives an ordered realization.
\end{proof}

\subsection{Placing rectangles}

Suppose \(H=\alpha a+\beta b\). Initially use \(\alpha\)
horizontal rows of height \(a\) below \(\beta\) vertical bands
of height \(b\). A row has a phase modulo \(b\), and a band
has a phase modulo \(a\), specifying the next start in the
horizontal direction. Initially the phases are zero. Continuing
with whole tiles preserves phase.

We recall the adjacent exchange from \cite[Section 5]{Turns}.
Let \(u\) be the height of a consecutive group of rows in one
phase, just below \(v\) consecutive bands also in one phase.
End the respective runs at \(x,x+\delta\) and resume them in
opposite order at \(x+\delta,x\), where
\[
              |\delta|\le b,\qquad \delta(u-vb)\ge0.
\]
For positive \(\delta\), two vertical stacks occupy the ends
of the height \(u+vb\) during the shift. For negative \(\delta\)
there are two horizontal groups there. Thus the gap costs
\(\delta(u-vb)\) in waste, and the phases change by
\(\delta,-\delta\), respectively. This describes the partition
of the region between the two cuts, with all other layers
unchanged. Coprimality lets us prescribe the two residues of
\(x\) and \(x+\delta\). Zero exchanges work in either direction
and can restore the order after a movement.

A batch specifies a positive number \(q\) of identical consecutive
groups, each comprising \(l\) rows, each to move by \(\delta\).
The groups partition all the rows. A negative shift uses \(k\)
vertical bands, a positive shift uses \(r\). Set
\[
 N=\sum_{\delta<0}q|\delta|,\qquad P=\sum_{\delta>0}q\delta .
\]
An optional initial or final operation on consecutive whole
batches is allowed. With all their rows in a common phase,
advance these rows by a width \(w\) divisible by \(a\),
putting vertical tiles in \(v\) layers in this gap. With
total row height \(u\ge vb\), the loss is \(w(u-vb)\).
No pre-existing band changes phase.

\begin{theorem}\label{exchange}
Suppose the data comprise at most four batches and at most one
of each of the two optional operations, with widths \(w_0,w_1\)
taken as zero when absent. Assume all the local exchange and
gap conditions hold and each row ends in phase \(W\bmod b\).
If the test of Theorem~\ref{move} succeeds for \(N,P,\res Wa\),
let \(l_0\) count its turns and \(q_0\) the total number of
groups with nonzero shift. Then one can pack with just the
indicated waste if
\begin{equation}\label{width}
              W\ge 160ab(l_0+q_0)+4ab+w_0+w_1 .
\end{equation}
The verifier tests the data using polynomial bit time without
traversing the groups or turns. An individual grid is accessible
in polynomial bit time.
\end{theorem}

\begin{proof}
With each sign separately, identify the requested movements
and the available row shifts with consecutive intervals of
cost starting at zero. Use the order of turns for requests and
the given order of row groups for supply. Take their intersections
in order of turns. On a positive intersection length, perform
one exchange of the specified bands against the corresponding
group of rows, with horizontal shift of this length in its given
direction. The signed compatibility persists and the waste is
additive. The bands in the group keep a common phase throughout
a turn. Every split row group receives exactly its prescribed
total. This uses no interchange of two horizontal rows or of
two vertical bands.

For each turn reserve one time slot plus a slot for every
supply interval of its sign ending during that turn, counting
an end coinciding with the end of the turn. Process the
intersections in those slots, using a straight continuation
for the last slot if it is empty. This gives \(l_0+q_0\)
slots. To locate a given one, use binary search on the turn
index. Its first slot is the number of preceding turns plus
the number of completed supply intervals of both signs. The
latter is obtained by at most four divisions from the cumulative
costs in Theorem~\ref{move}. Within a turn the offset gives
the rank among the remaining groups of its sign. Thus we also
know the part of the turn already executed and all the phases.

We give a width bound with room for all cuts. Each slot starts
with the horizontal rows below the vertical bands. At its start,
split the batches into completed groups, one possible partial
group per sign, and untouched groups. A batch with a partial
group has at most three pieces, and at most two batches
can have partial groups. More precisely, at most one batch
per sign can have any break between completed and untouched
groups in the given order. Isolating the selected group
adds at most one further piece. There are at most nine
horizontal pieces (even \(4+2\cdot2+1\) suffice).
On the band list cut at the prefix length of the turn and
the two ends of the moving interval. At most four pieces result.
Repetition within the turn leaves the selected interval intact.
An empty slot uses the resulting phases without a movement.

Use zero exchanges to move all horizontal pieces above the
selected piece past all vertical pieces, starting at the top.
Take the selected piece past any preceding vertical pieces,
perform the desired exchange and undo the entire order of
exchanges in reverse with zero shifts. This takes at most
\(2\cdot9\cdot4=72\) adjacent exchanges. Each is within a
consecutive height range, leaving all other pieces in place.

Use a frame of width \(160ab\) for each slot. At a boundary
\(L\) divisible by \(ab\) take the cut of a piece of phase \(p\)
and tile width \(c\) at \(L+\res pc\). Thus a piece can be
split on a horizontal line at the boundary, or adjacent pieces
of equal phase can be joined there. In exchange \(j\), starting
at one, choose \(x\) in
\([L+2jab,L+(2j+1)ab)\) by the two congruences.
The first cuts are at least \(L+2ab-b>L+b-1\).
Consecutive choices of \(x\) differ by at least \(ab+1\)
and at most one exchange in the frame has a nonzero shift.
Thus all new cuts exceed both preceding cuts, since \(ab\ge b\).
Even the last cut is less than \(L+145ab+b<L+160ab\).
Fill the straight runs to the specified new cuts with grids.
A piece not participating in an exchange continues straight
through it. In particular the shifted cuts of different
pieces do not create a common region of overlap between
successive frames.

At the left and right ends reserve
\((\lfloor w_i/(ab)\rfloor+2)ab\) for the optional operations,
putting any spare width at the right. The left operation starts
at zero. The right one starts at the cut of its participating
rows in the last frame. On its right and on all other runs
finish exactly at \(W\), possible by the final phases. The stated
bound pays for these regions. The construction also works with
no intermediate slots. Each frame now has a bounded number of
grids and its coordinates require only arithmetic on the given
parameters and indices. The verifier checks the row and band
counts, local signs, endpoint phases, width and total cost,
and recomputes Theorem~\ref{move}. No check iterates over a
binary multiplicity.
\end{proof}

\section{The last count at two tight slopes}\label{two}

For the applications assume \(4\le a<b\le\min(W,H)\),
\(\gcd(a,b)=1\) and write
\begin{equation}\label{parameters}
 \begin{split}
 W&=Qb+sD,\qquad H=(m+\beta)b+sF=\alpha a+\beta b,\\
 &s\in\{1,-1\},\quad D,F>0,\quad D+F<b,\quad C=b-D,\\
 &0<\alpha<b,\quad 1\le\beta<a,\quad m\ge1 .
 \end{split}
\end{equation}
The height has a unique expression as a nonnegative combination
of the two lengths. Put \(U=\alpha a=mb+sF\), so \(m\le a\),
with strict inequality for the positive sign. The smaller of
Barnes's two products for \(b\) is \(DF\) \cite{Barnes}.
Write the loss as \(DF+be\). An integer \(e\) is admissible if
\(DF+be\equiv WH\bmod ab\).

A column sample of size \(Q\) is ordinary. A special one has
size \(Q+s\). There are \(C\) ordinary and \(D\) special
samples. In residue order from zero the special ones come first
for the positive sign and last for the negative sign.

\begin{lemma}\label{clean}
Set \(g_x=V(x)-\beta\), \(t_x=H-bV(x)-aB(x)\).
Let \(G_i,K_i\) denote the sums of \(g_x,t_x\) on sample \(i\)
and let \(d_i\) indicate that the sample is special. There are
integers \(G,\mu,\lambda_i\) with \(\lambda_i\ge0\) and
\(\min_i\lambda_i=0\) such that
\[
    G_i=G+smd_i-\lambda_i,\qquad
    K_i=\mu+Fd_i+b\lambda_i,\qquad
    e=\mu+\sum_i\lambda_i.
\]
In particular \(e\ge0\). If \(e<\min(D,C-F)\) there
is a sample of each kind with \(\lambda_i=0\) and
\(0\le\mu\le e\).
\end{lemma}
\begin{proof}
With \(X\) horizontal tiles one has
\(K_i=(Q+sd_i)U-aX-bG_i\), since each tile of width \(b\)
is counted once. Take \(G=\max_i(G_i-smd_i)\) and
\(\mu=QU-aX-bG\), and sum. If no ordinary sample has
\(\lambda_i=0\), then \(\mu\ge-F\) from a special sample
with this property, and \(e\ge C-F\). Otherwise
\(\mu\ge0\), and the absence of such a special sample gives
\(e\ge D\).
\end{proof}

\subsection{The criterion}

Take \(\beta<m\). Define two minima and their attaining indices by
\[
 L=\res{-skb}a=\min_{1\le i\le\beta}\res{-sib}a,\qquad
 \tau=\res{szb}a=\min_{1\le i\le l}\res{sib}a,\qquad
 l=\begin{cases}m-1&s=-1,\\ \beta&s=1.\end{cases}
\]
Suppose \(z\le\beta\) and \(mL>kF\). Set
\begin{equation}\label{qh}
 q=(m\tau+zF)/a,\qquad h=(mL-kF)/a,\qquad T=h\tau .
\end{equation}
Our range is
\begin{equation}\label{strict}
  T<\min(D,C-F)
\end{equation}
and for \(s=1\) we require in addition
\begin{equation}\label{positive}
 T<a-D,\qquad
 E=\min_{1\le j\le m}\res{-jb}a\ \ge T,\qquad
 E>T\ \text{or}\ q=1 .
\end{equation}
We call the following size conditions the long-strip bounds,
as in \cite[Section 5]{Turns}.
\begin{equation}\label{long}
              b\ge4a^3,\qquad W\ge800a^4b.
\end{equation}

\begin{theorem}\label{mixed}
Assume \eqref{parameters}, \(z\le\beta<m\), \(mL>kF\),
\eqref{strict}, and \eqref{positive} if \(s=1\).
Then every packing has \(e\ge T\) as defined in \eqref{qh}.
Apply Theorem~\ref{move} with modulus \(a\), \(\beta\)
tokens, target \(\res Wa\), and the following two sizes and costs.
\[
\begin{array}{c|cc|cc}
  s&\text{forward size}&\text{backward size}&N&P\\\hline
 -1&k&z&qD&hC\\
  1&z&k&hC&qD
\end{array}
\]
For the positive sign with \(E=T\), also accept if
\begin{equation}\label{alt}
                      a\mid b+D,\qquad a\mid W.
\end{equation}
Failure excludes \(e=T\) at every width. Acceptance suffices
at admissible \(e=T\) under \eqref{width} for the groups in
the proof, or just \(W\ge b\) in \eqref{alt}.

Under \eqref{long}, let \(e_0\) be the least admissible integer
at least \(T\). The minimum loss is \(DF+be_0\), except that
one adds \(ab\) if \(e_0=T\) and the test fails. Both the
optimum and an indexed packing are computable in polynomial
bit time, with an \(O(\mathcal L)\)-bit certificate.
\end{theorem}

The waste inequality is from \cite[Theorems 4.4 and 4.5]{Turns}.
We give the sample argument to identify all the equality
conditions used by the new test.

\begin{proof}
The minima satisfy
\begin{equation}\label{det}
                   zL+k\tau=a,\qquad k+z>\beta .
\end{equation}
Here is the determinant argument of \cite[Lemma 4.3]{Turns}.
Use the lattice \(\{(i,t):t+sbi\equiv0\bmod a\}\),
of index \(a\), with vectors \((k,L),(-z,\tau)\).
If their determinant were larger than \(a\), the half-open
parallelogram would contain another lattice point \((i,t)\)
with \(-z<i<k,\ 0<t<L+\tau\le a\), using index one
in both minima. If \(i>0\), subtract \((k,L)\). This leaves
a negative index of magnitude at most \(\beta\) and a
nonnegative cost below \(\tau\). If \(i<0\) subtract the
other vector similarly. Zero index is impossible. If \(k+z\le
\beta\), their difference in the direction of nonnegative cost
also violates one of the minima. Thus \eqref{det} holds.
The two vectors form a lattice basis. The lattice congruence
for \((m,F)\) gives the positive integers in \eqref{qh} with
\[
                      m=qk+hz,\qquad F=qL-h\tau.
\]

Put \(f_x=sg_x\), so \(t_x+sbf_x\equiv0\bmod a\).
For any such pair \(f,t\), \(t\ge0\), we have
\begin{equation}\label{twoineq}
            kt\ge Lf\quad(f\le\beta),\qquad
            zt\ge-\tau f\quad(f\ge-l).
\end{equation}
For the first, if \(0<f\le k\) use \(t\ge L\).
If \(k<f\le\beta\), subtract \((k,L)\) and use induction.
The other follows the same way. Equality in either inequality
puts the lattice point on the ray of the corresponding basis
vector, hence at an integral multiple of it.

Suppose \(e\le T\). Call a sample with \(\lambda_i=0\)
clean. For \(s=-1\), \(f_x=\beta-V(x)\le\beta\)
and \(f_x\ge1-m\) throughout. For \(s=1\), first suppose
\(\mu<E\). Every column of a clean ordinary sample has
\(V(x)\le\beta\), since a positive increment at most \(m\)
would cost at least \(E\). Mark the closest clean ordinary
residues to either side of the special interval.
In consecutive periods their separation across this interval
is at most
\[
             D+1+\sum_i\lambda_i\le a.
\]
Indeed the skipped ordinary residues are disjoint and have
positive \(\lambda_i\). At the left wall the right mark alone
suffices, and marks outside the board see zero tiles. Every
vertical tile meeting a special column touches a mark. Thus
\(V(x)\le2\beta\) on the special columns, sufficient for
the first inequality of \eqref{twoineq}. The second holds on
ordinary columns because \(f_x\ge-\beta\).

Apply the first inequality to a clean special sample and the
second to a clean ordinary one. Their sums give
\[
         k(\mu+F)\ge L(m+sG),\qquad z\mu\ge-\tau sG .
\]
Consequently \(a\mu\ge\tau(mL-kF)=aT\).
This proves \(e=\mu=T\), and all samples are clean. Both
inequalities are equalities, so on each special sample \(f_x\)
is \(k\) times a nonnegative multiplicity of sum \(q\), and on
each ordinary sample \(f_x\) is \(-z\) times a nonnegative
multiplicity of sum \(h\). Indeed the two sums are determined
by \(m=qk+hz,\ F=qL-h\tau\). The same argument applies when
\(s=1,\ \mu=E\) if all ordinary columns still have \(V(x)\le\beta\).
Lemma~\ref{interval} now gives exactly the table in the statement.

Consider separately the arithmetic of the tie \(E=T\) for
the positive sign. Here \(q=1\), so \(F=L-T<a\), and
testing \(m\) in the minimum gives \(F\ge T\).
The attaining index for \(E\) must equal \(a-hz\) since
\(T\equiv hzb\bmod a\) and \(0<hz<m<a\).
As this index is at most \(m=k+hz\), we have
\[
                  zL+k\tau=a\le k+2hz,\qquad L\ge2h\tau .
\]
This forces \(\tau=1,\ L=2h,\ F=T\), and \(a-hz=m\).
These identities hold independently of a packing.

The only outstanding possibility for a packing is
\(\mu\ge E\) and an ordinary column with \(g_x>0\). Now
\(e=\mu=E=T\), all samples are clean, and this increment
is precisely \(m\). It uses the entire cost of its sample.
Every other column of that sample has \(t_x=0\), hence
\(g_x=0\). Thus \(G=m\). In every ordinary sample
there is exactly one increment \(m\), and in every special
sample there are two. Indeed the sums are \(m,2m\), and
each positive increment costs at least \(T\) out of budgets
\(T,2T\).

We have \(V(x)=\beta+m I_x\) for a zero-one sequence \(I\).
Each run of ones has length divisible by \(a\). At its first
column the starting phase gains at least \(m>\beta\) intervals,
and this population is unchanged across internal boundaries.
It must decrease at the end. The assertion includes runs at
either wall. There are \(C+2D=b+D\) ones. Moreover summing
\(V\) on each class modulo \(a\) gives equal totals since the
intervals have length \(a\). The same is true of \(I\), so
the constant \(\beta>0\) forces \(a\mid W\). This proves
\eqref{alt}. Conversely fill the first \(b+D\) units of the
horizontal region to height \(mb\) with vertical tiles and
continue horizontally. The \(\beta\) bands run straight across.
The waste is \((b+D)F=DF+bT\).

For the ordinary construction take the following batches.
\[
\begin{array}{c|c|c|c}
  \text{groups}&\text{height per group}&\text{shift}&\text{bands}\\\hline
  q&kb+sL&sD&k\\
  h&zb-s\tau&-sC&z
\end{array}
\]
The heights are positive multiples of \(a\) with total \(U\).
All horizontal phases finish at \(W\bmod b\) and the cost is
\(qDL+hC\tau=DF+bT\). Apply Theorem~\ref{exchange}.
Here \(q+h\le m\le a\) and \(k+z\le m\).
The turn count fits \eqref{long}. For instance the general
test with sizes at most \(\beta<a\) has at most \(6a+2\)
turns. Indeed \(M<2a\), and in the large range at the two
extreme indices \(-1,J\), either \(|u|\le R\) and
\(|v|\le n/R+K\), or \(|v|<K\) and \(|u|\le n/K+R\).
The intermediate pairs have no greater sum of absolute values
by convexity.

Finally the long-strip construction of \cite[Theorems 5.1 and
6.3]{Turns} applies to these same batches with any required
positive correction of at most \(a\) units of \(b\), provided
the resulting loss is admissible. Its closed sequence of exchanges
restores the horizontal phases and finishes the vertical ones.
The size hypotheses hold since \(F<qL<a^2\) and
\(H<3ab\). Use the correction \(e_0-T\) if positive,
or \(a\) when \(e_0=T\) is excluded. This proves optimality.
The minima are computable by the Euclidean hull algorithm of
\cite[Lemma 22.2]{Uniform}, or by minimizing a remainder with
a quotient variable \cite{Lenstra}. All scalar fields and
indices in Theorems~\ref{move} and \ref{exchange} have
\(O(\mathcal L)\) bits, as do those of the correction.
\end{proof}

\begin{corollary}\label{paired}
Let \(t\ge1\), \(l=7t,\ y=12t+2\), and put
\[
 \begin{aligned}
 a&=42t+5,& b&=(l+2)y+4a^3,& D&=ly,\\
 H&=(a+1)b-1,&W&=Qb-D,& Q&>800a^4,
 \end{aligned}
\]
where \(Qb\equiv D-y\pmod a\). Then
\[
 \begin{split}
 \opt(W,H;a,b)&=\frac{WH-D-b}{ab},\\
 \opt(W+a,H;a,b)&=\opt(W,H;a,b)+a.
 \end{split}
\]
The construction for the first count has \(7t+3\) turns,
with polynomial bit-time access by index.
\end{corollary}
\begin{proof}
Take
\[
 k=3,\quad z=3l+1,\quad \beta=z+1,\quad m=z+3,\quad s=-1.
\]
Here \(m+\beta=a+1\), \(F=1\),
\(3b\equiv2\) and \(zb\equiv-1\bmod a\).
Indeed \(7y=2a+4\) and \(6(l+2)=a+7\), so
\(6b\equiv4\bmod a\) and \(a\) is odd. Also
\(2z=a-3\), proving the second congruence. These imply
\(\gcd(a,b)=1\), and the attaining index for positive
residue one is \(a-z>\beta\). Thus \(L=2,\ \tau=1\),
\(q=h=1\) and \(T=1\). The height coefficient
\(\alpha=(mb-1)/a\) is integral and lies in \((0,b)\).
Both \(D,D-a\) are greater than one and meet \eqref{strict}.
The width is a filling sum since \(W>ab\), by reducing
the number of copies of \(b\) modulo \(a\).

The goal is \(a-y\). The shorter range in Theorem~\ref{move}
has one vertex missing, namely \(z+2\) of the rotation on
\(z+3\) vertices. In reverse, add \(z\) once, subtract
three \(l\) times down to one, then add \(z\) again.
This is a simple path to \(\beta\), giving \(u=-l,v=-2\).
The forward requirement \(ly\) is met exactly at width \(W\),
and the backward budget \(2y+4a^3\) leaves one initial turn
of length \(4a^3\). This realizes \(e=1\), so it is admissible.
Increasing the width by \(a\) leaves the goal unchanged and
reduces the forward budget by \(a\). The proposed count at
\(e=1\) increases by \((H+1)/b=a+1\), an integer, and
Theorem~\ref{mixed} excludes exactly its last tile.
\end{proof}

Taking the least eligible \(Q\) gives inputs of length
\(O(\log(2t))\), with all four dimensions and the optimum
unbounded. The turn count describes this particular certificate.
It gives no lower bound on the size of other descriptions.

\section{Equality at the residue product}\label{passes}

Assume \eqref{parameters}, now allowing \(m\le\beta\).
Here we first ask whether \(e=0\) is attainable. Assume it
is admissible. By Lemma~\ref{clean} all ordinary columns
are full. Thus \(V(x)=\beta\) and \(B(x)=\alpha\) there,
by uniqueness. On each special sample we have
\begin{equation}\label{special}
     \sum f_x=m,\qquad \sum t_x=F,\qquad f_x=s(V(x)-\beta).
\end{equation}

\begin{proposition}\label{ray}
Take \(L,k\) as in Section~\ref{two}, and suppose
\(mL=kF\). For \(s=1\) require also \(D<a\) or \(m\le\beta\).
Then \(q=m/k\) is integral. A necessary test for equality
is Theorem~\ref{move} with both sizes \(k\), target
\(\res Wa\), and \((N,P)=(qD,0)\) for the negative sign,
\((0,qD)\) for the positive sign. It is sufficient under
\eqref{width} for \(q\) groups.
\end{proposition}
\begin{proof}
The minimum vector \((k,L)\) is primitive in the lattice used
above, since a proper divisor in the lattice would improve
the minimum. Thus \((m,F)\), lying on its ray, is an integral
multiple. For the positive sign \(f_x\le\beta\) follows
from the height bound when \(m\le\beta\) or from the ordinary
columns on either side when \(D<a\). For the negative sign
this inequality is automatic. The sum of \(kt_x\ge Lf_x\)
is tight on every special sample. Its equality condition gives
exactly the multiples of the minimum vector, proving necessity
by Lemma~\ref{interval}. Use \(q\) groups of height \(kb+sL\)
with shift \(sD\), of total cost \(DF\).
\end{proof}

\subsection{The cost of returning a group}

Write
\begin{equation}\label{price}
 \ell=\res{-sb}a,\qquad F=m\ell+ja,\qquad
 \rho=\res{-sW}a,\qquad c=\frac{\beta\rho-mD}{a}.
\end{equation}
Both \(j,c\) are integral. For \(c\) use
\((WH-DF)/b=\beta W+QU+smD\).
Here \(\rho\) measures distance in direction \(-s\) on the
vertical phases. Define
\[
 R=\begin{cases}
 \min(\beta,m),&s=1,\\
 \min(\beta,\max(0,m-2)),&s=-1 .
 \end{cases}
\]

\begin{theorem}\label{pass}
Assume \(j\ge0\).
\begin{enumerate}
\item If \(c\le0\), equality is attainable for
\(W\ge1600a^2b\).
\item If \(c>0\) and \(R=0\), equality is impossible.
\item If \(c>0,\ R>0\) and \(\min(m,\beta)\ell<a\),
a necessary condition at any width is
\begin{equation}\label{returns}
                 (a-\rho)\ce{c/R}\le jD .
\end{equation}
This condition is sufficient for \(W\ge160a^3b\).
For sufficiency alone it is enough that \(R\ell<a\).
\end{enumerate}
The positive tests give certificates of linear bit length,
with polynomial bit-time verification and direct access to
each grid.
\end{theorem}

\begin{proof}[Necessity]
Suppose \(c>0\) and \(e=0\). On each special sample follow
the prefix sums \(Z,T'\) of \(f_x,t_x\) in increasing column
order. They satisfy
\begin{equation}\label{levels}
                  0\le Zb+sT'\le mb+sF.
\end{equation}
Indeed, the sum \(P(x)\) of \(B\) on the current sample up
to \(x\) counts horizontal starts at most \(x\). For \(s=1\)
and \(x=ib+p,\ 0\le p<D\), it lies between \(i\alpha\)
and \((i+1)\alpha\), by the flanking ordinary columns
(or the wall values zero and \(Q\alpha\)).
Since
\(aP(x)=(i+1)U-bZ-T'\), this gives \eqref{levels}.
For \(s=-1,\ C\le p<b\), the bounds are
\((i+1)\alpha,(i+2)\alpha\), and
\(aP(x)=(i+1)U+bZ-T'\). These also give \eqref{levels}.

It follows that \(0\le Z\le m\), since \(0\le T'\le F<b\).
For \(s=-1\), a prefix of level zero has no cost, and at
level \(m\) all cost is spent. A zero-cost column is full
and has \(f_x=0\). Thus, between the first and last nonzero
steps the level lies in \([1,m-1]\) for this sign. In particular
a negative step has magnitude at most \(\max(0,m-2)\).

We also have \(|f_x|\le\beta\). This follows from the prefix
bound if \(m\le\beta\). Otherwise \(mD<\beta\rho\)
implies \(D<a\), and the same two flanking probes used
in Theorem~\ref{mixed} give \(V(x)\le2\beta\).
Consequently every negative step has magnitude at most \(R\).

For the negative sign sum \(f_x\) by \(i=\res xa\), and
for the positive sign by \(i=\res{-1-x}a\). In either case
the result at \(i\) is
\begin{equation}\label{net}
                         \beta\ind{i<\rho}-c .
\end{equation}
In fact each interval of width \(a\) contributes one to each
class. For \(s=-1\) the first \(\rho\) classes have an extra
column of the constant \(\beta\) term. For \(s=1\) and
\(\rho>0\) these are the shorter classes after reversing
the order, and the constant term has negative sign. The total
\(mD\) fixes the common offset. This already proves the
impossibility for \(R=0\).

Under the price hypothesis, write \(t_x=\ell f_x+a j_x\).
The congruence follows from the height, and
\(j_x\ge0\) since \(\ell f_x<a\). A negative step uses at
least one unit of \(j_x\). On each special sample
\(\sum j_x=j\) by \eqref{special}, and on the ordinary
ones there are no steps. Each of the \(a-\rho\) negative
totals in \eqref{net} needs at least \(\lceil c/R\rceil\)
negative steps. This proves \eqref{returns}.
\end{proof}

\begin{proof}[Construction and verification]
When \(c\le0\) use \(m\) groups with shift \(sD\), each against
one band. Take heights \(b+s\ell\), adding \(sja\)
to the last. All are positive multiples of \(a\) because
\(F<b\), and their sum is \(U\). In direction \(-s\) on the
bands, assign \(\rho\) steps to each and the extra \(-ac\)
steps to the first. These suffice by intersecting the two
lists of costs as in Theorem~\ref{exchange}. There are at most
\(m+\beta\) slots, omitting zero requests. Alternatively take
the theorem's canonical sequence with both sizes one, which
also fits the stated width.

Suppose \(c>0\), so \(0<c<\beta,\ 0<\rho<a\). Give each of
the first \(\beta-c\) bands \(\rho\) individual steps in direction
\(-s\). Partition the last \(c\) bands into groups of \(R\)
and one possible smaller group, in order. Each group is to
take \(a-\rho\) steps in direction \(s\), called returns.
Thus each group remains in a common phase. There are
\[
             M=(a-\rho)\ce{c/R}
\]
return events. Their sizes sum to \(c(a-\rho)\), counting
repetitions. Order the returns by group, and distribute
them in this order among \(D\) passes, up to \(j\) events
per pass, filling earlier passes first. This is possible by
\eqref{returns}.

Pass \(i\), starting with \(i=0\), takes all horizontal rows
from phase \(si\) to phase \(s(i+1)\) modulo \(b\).
Maintain a prefix in the new phase and a suffix in the old.
A forward step extends the prefix by height \(b+s\ell\)
against one of the first \(\beta-c\) bands. A return of
size \(r\) retracts it by height \(rb-s(a-r\ell)\) against
the corresponding last group. The two shifts on the rows are
\(s,-s\), so both exchanges are legal by \(R\ell<a\).
Do the following.
\begin{enumerate}
\item Begin with one forward step if \(s=-1\).
\item For each assigned return of size \(r\), take \(r\)
forward steps and then that return.
\item Take the remaining ordinary forward steps to make the
net level \(m\). In the last step add \(sa\) to the height
for each unused return allowance of this pass.
\end{enumerate}
There is a last forward step since \(m\ge3\) if \(s=-1\)
and \(R>0\). The endpoint adjustment keeps its height positive
by \(F<b\). At every intermediate stage the prefix height is
\(Zb+sT'\), with \(Z\) the net level and \(T'\) the cost so far
in this pass. Each block of \(r\) forward steps followed by
its return costs \(a\). The entire pass costs \(F\).
The intermediate levels lie in \([0,m]\) for \(s=1\) and
\([1,m-1]\) for \(s=-1\) by the definition of \(R\).
Thus the prefix stays inside the row list and ends at \(U\).
The number of individual forward steps is
\[
                mD+c(a-\rho)=(\beta-c)\rho ,
\]
so these use precisely their assigned budgets, in increasing
band order. The total waste is \(DF\).

Each of the \((\beta-c)\rho+M\le\beta(a-1)\) steps
or events uses one frame of width \(160ab\) as in
Theorem~\ref{exchange}. There are at most three pieces of
the horizontal list and six of the band list, including the
partial group of each sign. Use the final frame to finish
all pieces at \(W\).

We detail the indexing, since the number of frames can be
exponential. Write \(c=vR+w,\ 0\le w<R\), and \(y=a-\rho\).
The summed size of the first \(l\) returns is
\[
 B(l)=R\min(l,vy)+w\max(0,l-vy).
\]
With \(l_i=\min(ij,M)\), the start index of pass \(i\)
is \(mi+l_i+B(l_i)\). Binary search finds the pass.
Within it the first \(l-l_i\) return blocks occupy
\(l-l_i+B(l)-B(l_i)\) frames after the possible initial
forward step. This gives a second binary search. A completed
return block changes the prefix height by \(sa\), and the
other prefix contributions are multiples of the forward height
until the last step. The total number of returns completed
and the remaining frame index after subtracting that total
give the two band positions by division by \(y,\rho\),
respectively. This supplies all data for each exchange, using
polynomial bit time and a constant number of input-sized
integers. Checking \eqref{returns} and the formulas for the
pass, total cost and final phases verifies all frames at once.
\end{proof}

\begin{example}
For \(W=572119199,\ H=931,\ a=9,\ b=109\) one has
\(s=-1,\ \beta=4,\ m=5,\ \ell=1,\ F=50,\ j=5,\ D=1\).
The goal in \eqref{price} is \(8\) and \(c=3\).
Just one return of size three is needed. The pass uses
eight forward steps. The bound is attained.
\end{example}

\subsection{From equality to all requests}

Here the correction can be especially short. We include the
argument to reduce both width and long-side requirements.

\begin{theorem}\label{unit}
Under \eqref{parameters}, suppose
\[
 \res{-sb}a=1,\qquad b\ge a\beta,\qquad W\ge 1600a^3b,
 \qquad m\ge2\ \text{if}\ s=-1.
\]
Put \(e_0=\res{(WH-DF)/b}a\). If \(e_0=0\), apply
Theorem~\ref{pass}. On rejection put \(e=a\). In every
other case put \(e=e_0\). Then
\[
             \opt(W,H;a,b)=\frac{WH-DF-be}{ab}.
\]
An optimum has a certificate of \(O(\mathcal L)\) bits verifiable
in polynomial bit time with direct access to individual grids.
\end{theorem}
\begin{proof}
As \(1\le m\le a,\ F>0,\ F\equiv m\bmod a\), we have
\(F=m+ja\) for \(j\ge0\). The other price hypothesis is
automatic since \(\beta<a\). Lemma~\ref{clean} and the
congruence prove the upper bound using Theorem~\ref{pass}
when needed. Suppose \(1\le e\le a\).

Before the \(m\) ordinary shifts of the \(c\le0\) construction,
take a group of height \(b+s\) at the bottom of the horizontal
stack and shift it by \(sb\), against individual bands, \(e\)
times. It fits since \(U\ge b+s\) by the hypothesis on \(m\).
Each traversal restores the horizontal phase and costs exactly
\(b\). The subsequent \(m\) groups cost \(DF\). The available
motion in direction \(-s\) is
\[
             eb+mD\ge\beta\rho,\qquad
             eb+mD\equiv\beta\rho\pmod a
\]
by \(b\equiv-s\pmod a\) and admissibility. Assign the extra
multiple of \(a\) to the first band. Splitting the traversals
and shifts among individual bands is legal by the same
adjacent exchanges, with a straight continuation for a zero
allocation.

For completeness, the horizontal supply prefix after \(i\)
operations is
\(b\min(i,e)+D\max(0,i-e)\). The band demands have at most
two distinct entries. Use one slot per operation plus one
per completed positive demand as in Theorem~\ref{exchange}.
Before a traversal the row stack is in phase zero, and on
finishing the last traversal the same holds. During the
subsequent shifts one prefix has moved and only one group
can be partially moved. The two lists each have at most
three pieces in a frame. At most \(e+m+\beta\) frames
suffice. This proves the size, verification and access claims.
\end{proof}

More generally, under \eqref{long}, if
\(\alpha\ge\lfloor b/a\rfloor+a\beta\), the positive corrections
of \cite[Proposition 6.1 and Theorem 6.3]{Turns} turn either
Proposition~\ref{ray} or the two-sided cases of
Theorem~\ref{pass} into decisions for all requests.
For the latter, \(j\ge0\) gives the ordinary partition.
When \(c>0,\ R>0\), rejecting equality using
\eqref{returns} requires \(\min(m,\beta)\ell<a\).
If only \(R\ell<a\) holds, the inequality gives a
sufficient construction and failure leaves the case undecided.
The earlier result used a separate search in the numerical
parameter \(a\) for the possible equality count.

\section{Other uses and verification scope}

Theorem~\ref{exchange} is also useful as a sufficient test when
the column multiplicities are not forced. We give two precise
applications. Bounds on the count in these applications come
from the indicated earlier results.

\subsection{Two filled gaps}

In \cite[Proposition 6.2]{Turns}, with its notation, put
\(i=\lfloor q/2\rfloor,\ j=q-i,\ x=\res Da\).
The three batches between the gaps have respective numbers of
groups \(i,n,j\), and horizontal displacements \(x,x-a,D-a\).
Their numbers of moving bands are \(k,z,k\).
Use forward size \(z\), backward size \(k\) and
\[
                        N=n(a-x),\qquad P=ix+j(D-a).
\]
Indeed the middle shift is negative and both outer ones are
nonnegative. The first gap acts on the first two batches,
the last gap on the last two. The first two batches begin at zero. The middle batch
enters the second gap at \((D-x)+(x-a)=D-a\), exactly the phase of the
last batch. Thus replacing the order of the intervening exchanges
by the one from Theorem~\ref{move} leaves both gap operations
and their waste unchanged.

For \cite{Intervals}, use the notation of its Section 2 with
\(c=\lceil(z-\beta)/k\rceil\), \(r=z-ck\), \(d=\min(q,hc)\).
For the mixed term the two totals at sizes \(k,r\) are
\[
                         N=(q+hc)D,\qquad P=hC .
\]
For the term with a pair of covering weights \(w_1,w_2\),
write \(x=\res{D-w_1b}a,\ y=\res{D-w_2b}a\).
The shifts on \(hc,h,d,q-d\) groups, respectively, are
\(-x,D-x-y,-y,-D\), omitting an empty batch. The covering
inequality gives \(D-x-y\ge0\), so the two totals are
\[
                 N=hc x+dy+(q-d)D,\qquad P=h(D-x-y).
\]
The two gaps of widths \(w_1b-D+x,w_2b-D+y\) remain at
the beginning and end. The first two batches start the
intervening exchanges in phase \(w_1b-D+x\), the others
at zero. The middle two enter the last gap in the common
phase \(-y\bmod b\). Hence a successful test with
\eqref{width} suffices at the same loss. In both applications
failure of this particular test gives no upper bound.

\subsection{What the certificates decide}

For each exact decision, a verifier recomputes the normalization,
hypotheses, count and the indicated choice of construction. The
data consist of a constant number of integers, including the
case, group and path parameters. If \eqref{width} is used the
verifier may take the precise end allowances in its proof.
All operations used in the tests, including modular inverses,
floors, ceiling divisions and binary searches, take polynomial
bit time. Thus there is an accepted certificate for each
positive request at most the certified count. The local placement
invariants prove soundness without expanding a layout. Each
rejection above a stated optimum follows from the corresponding
upper bound. At smaller widths failure of a construction alone
does not imply infeasibility.

The proof of Theorem~\ref{ex} has a separate Lean formalization,
including the step from real placements and the extension in
width. The other decision and indexing arguments are mathematical
proofs. Among their restrictions, the argument for
Theorem~\ref{mixed} needs a forced profile. For example, at
\(s=1,\ E=T,\ q>1\) the tie calculation no longer forces
a positive increment on a clean ordinary sample to equal \(m\).
The proof with the binary sequence \(I_x\) does not apply. More generally when both terms in \eqref{forced} can
be present at a column, the argument through excursions
does not recover two separate movement budgets. The existence
of polynomial-bit certificates for unrestricted binary pallet
loading remains unresolved.

\end{document}